\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=27mm]{geometry}
\usepackage{microtype,booktabs,array,enumitem}
\usepackage[english]{babel}
\usepackage[hidelinks]{hyperref}
\usepackage{needspace}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\EA}{\mathsf{EA}}
\newcommand{\Bit}{\operatorname{Bit}}
\newcommand{\Good}{\operatorname{Good}}
\newcommand{\Lin}{\operatorname{Lin}}
\newcommand{\Ch}{\operatorname{Ch}}
\newcommand{\Same}{\operatorname{Same}}
\newcommand{\Rfn}{\operatorname{Ref}}
\newcommand{\Top}{\operatorname{Top}}
\newcommand{\Mix}{\operatorname{Mix}}
\newcommand{\Lex}{\operatorname{Lex}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\SP}{\operatorname{SP}}
\newcommand{\CSP}{\operatorname{CSP}}
\newcommand{\Par}{\operatorname{Par}}
\newcommand{\Onto}{\operatorname{Onto}}
\newcommand{\IIA}{\operatorname{IIA}}
\newcommand{\Dict}{\operatorname{Dict}}
\newcommand{\WE}{\mathcal W}
\newcommand{\LE}{\mathcal L}
\setlist{itemsep=3pt,topsep=5pt}
\hypersetup{pdftitle={Gibbard--Satterthwaite's Theorem in Elementary Arithmetic},
 pdfauthor={Santiago Calderón Rodríguez},pdflang={en},
 pdfsubject={Finite social choice and bounded induction. Version 1.0},
 pdfkeywords={strategyproofness, Gibbard--Satterthwaite, elementary arithmetic, weak preferences}}
\title{Gibbard--Satterthwaite's Theorem\\in Elementary Arithmetic}
\author{Santiago Calderón Rodríguez}
\date{\small 1 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove finite versions of the Gibbard--Satterthwaite theorem in
elementary arithmetic $I\Delta_0(E)$, where $E(x)=2^x$, and obtain
their graph translations in $I\Delta_0+\mathrm{exp}$.
On the full domain of linear orders, an onto,
individually strategyproof choice rule selects the top alternative of a fixed
voter. On the full domain of weak orders, an individually strategyproof rule
selects a weak maximum of a fixed voter, under either surjectivity or
the Pareto condition of unanimous strict preference.
We first prove a relative result in elementary arithmetic. Choices from
elevated pairs define a welfare table, choices from triples give transitivity,
and a refinement favouring the actual winner handles individual indifference.
We identify the Arrow premise of this reduction with the finite weak-order
sentence proved in a companion paper. The Pareto and individual
strategyproofness result also holds for finite indexed societies with supplied
index bounds, a coalition algebra containing each singleton, and bounded
quasi-partition embedding. Different copies of
a profile may have different winners. Individual strategyproofness implies that
every voter is indifferent between these winners, which lets the same
dictator be carried over to every index.
\end{abstract}

\noindent{\small \textbf{2020 Mathematics Subject Classification.}
Primary 03F30. Secondary 91B14, 03B30.}

\section{Introduction}\label{sec:introduction}
A voting rule selects a single alternative from reported preferences.
Under individual strategyproofness, no voter can obtain a strictly
better outcome by changing only their own report, as judged by the
voter's true order. With three or more alternatives, a strategyproof rule
with full range has a dictator on the unrestricted linear domain
\cite{Gibbard,Satterthwaite}. We establish a uniform upper bound on
the arithmetic strength needed to prove this assertion, with the
numbers of voters and alternatives universally quantified.

Write $\EA=I\Delta_0(E)$ for elementary arithmetic in a language with
$E(x)=2^x$. Let $\theta_L$ express the preceding theorem using finite
choice tables. Its weak-preference counterparts $\theta_{W,O}$ and
$\theta_{W,P}$ assume, respectively, surjectivity and the Pareto condition of
unanimous strict preference, in addition to individual strategyproofness.
In both, a fixed voter ranks the winner at least as high as every alternative.
The indexed sentence $\theta_{\rm idx}$ has Pareto and individual
strategyproofness as strategic hypotheses. It also requires numerical bounds
on the presentation, an algebra representing every singleton, and a bounded
embedding of quasi-partitions. Definitions of the four sentences appear in
Sections~\ref{sec:rules} and~\ref{sec:indexed}. Our main conclusion is
\begin{equation}\label{eq:absolute}
 \EA\vdash\theta_L\land\theta_{W,O}\land\theta_{W,P}\land\theta_{\rm idx}.
\end{equation}
The graph translations of these sentences are consequently theorems of
$I\Delta_0+\mathrm{exp}$.

The strategic construction first establishes the relative implication
\begin{equation}\label{eq:main}
 \EA\vdash\theta_A\longrightarrow
 (\theta_L\land\theta_{W,O}\land\theta_{W,P}\land\theta_{\rm idx}).
\end{equation}
Here $\theta_A$ is the weak-order Arrow sentence defined in
Section~\ref{sec:arrow}. We apply it to a welfare table satisfying
Pareto and independence of irrelevant alternatives (IIA). The proof of
\eqref{eq:absolute} then invokes the arithmetic Arrow theorem of
\cite[Theorem 4.4]{ArrowEA}. Proposition~\ref{prop:alignment} identifies
the two arithmetic formulas for every admissible table. A reader interested
in the reduction alone can use \eqref{eq:main} independently.

The correspondence between voting rules and welfare functions goes back
to Gibbard and Satterthwaite. We use the pair-elevation proof presented
in higher-order logic by Nipkow~\cite[Section 6]{Nipkow}. The passage from
weak to strict reports likewise has a classical antecedent in
Satterthwaite's winner-preserving tie breaking~\cite[Section 6, Lemma 9
and Theorem $1'$]{Satterthwaite}. With weak preferences the theorem
states a necessary condition. How a rule selects among a dictator's tied
maxima is a further question \cite{Larsson}. A Lean formalisation
likewise obtains the strict-domain result from Arrow \cite{RamosLean}.
Istrate, Bonchi\c{s} and Cr\u{a}ciun~\cite[Section 4, Theorem 33]{Istrate}
give size bounds for Frege refutations of propositional instances. Here
the bound concerns provability of the arithmetical sentences above.

Eastaugh proved a finite Arrow theorem in $\mathsf{RCA}_0$ and proposed
an elementary-arithmetic upper bound for its first-order version
\cite[Theorem 4.5 and Conjecture 4.6]{Eastaugh}. His Leeds seminar
\cite[slides 21--23, 29--30]{EastaughSlides} treats both coalitional and
individual manipulation and asks the corresponding arithmetic question.
Our results address explicit full-domain tables and finite indexed
presentations with bounds. Section~\ref{sec:scope} explains the scope
of this answer for presentations given by sequences.

Sections~\ref{sec:linear} and~\ref{sec:bridges} develop the strategic
argument. Section~\ref{sec:graphs} codes the induced rule and the
inductions on voter reports. Section~\ref{sec:indexed} deals with
representatives and repeated profiles. The tables use all binary input
codes, with domain conditions applied only to valid profiles.
The appendices give the order and arithmetic lemmas used to construct
the witnesses.

\section{Preferences and the arithmetic statements}\label{sec:theory}
\subsection{The theory and its coding convention}\label{sec:language}
We use the language $0,S,+,\cdot,<,E$, where $E(x)$ denotes $2^x$,
Robinson arithmetic, $s<t\leftrightarrow\exists u\,(t=s+Su)$, the
equations $E(0)=1$ and $E(Sx)=E(x)+E(x)$, and induction with parameters
for all formulas with term-bounded quantifiers in this language.
Write $x\le y$ for $x<Sy$. A bounded formula in this language is denoted
$\Delta_0(E)$. Elementary ordered-semiring identities used below follow
from the arithmetic axioms by quantifier-free induction. For example,
induction in $z$ proves $x+(y+z)=(x+y)+z$ and
$x(y+z)=xy+xz$ from their recursion equations; induction in a second
variable then gives commutativity and multiplicative associativity.
Order cancellation follows from these identities and discreteness.

The graph interpretation used below has a standard conservativity theorem.
Pollett~\cite[Section 2, Theorem 6]{Pollett}, attributing the result to
Kaye, states conservativity for old-language sentences of
$I\Delta_0(\mathrm{exp})$ over $I\Delta_0+\mathrm{exp}$. His
functional symbol is unary, with successor equation
$\mathrm{exp}(Sx)=\mathrm{exp}(x)\cdot2$. Multiplication by $2$
is provably doubling. The auxiliary operations of his base language have
bounded arithmetical definitions and polynomial bounds. The arithmetic
above interprets in that presentation, including the strict and non-strict
order conventions. The usual $\Delta_0$ graph
$\operatorname{Pow}(b,x,z)$ for $b^x=z$ has provable base and product
laws and is single-valued in $I\Delta_0$
\cite[Section 1.3.1, p.~98]{Buss1998}. The relational totality axiom
supplies existence. In the functional theory, bounded induction on
$\operatorname{Pow}(2,x,E(x))$ identifies $E$ with this graph at base
$2$. At zero use $E(0)=1$. For the step, apply the product law with
$\operatorname{Pow}(2,1,2)$ and use $E(Sx)=2E(x)$.
Replace each $E$-subterm by its graph value within the appropriate
variable scope. External structural induction on terms and formulas,
using existence and uniqueness of values, shows that each fixed
sentence $\sigma$ is equivalent in the functional theory to its
old-language graph translation $\sigma^{\rm gr}$. By conservativity,
a functional proof yields an old-language proof of $\sigma^{\rm gr}$.
The induction formulas used here are bounded in the functional language.
The graph translation need not preserve their literal bounded syntax.

All coded functions below are abbreviations for bounded graphs with
unique outputs under their stated guards. Appendix~\ref{app:coding}
proves the arithmetic facts needed for division, bit construction,
selection and scanning. In an argument described as induction on
$k\le N$ with invariant $\Phi(k)$, the licensed induction formula is
$k\le N\to\Phi(k)$, with every parameter fixed. Thus this terminology
does not introduce an additional principle of finite induction.

Throughout, $[t]=\{0,\ldots,t-1\}$, and $aRb$ means that $a$ is
weakly preferred to $b$. We fix $n>0$ voters and $m\ge3$ alternatives
in the social-choice arguments; arithmetic lemmas have their own
explicit guards. The symbol $\vdash$ denotes metamathematical
provability, not a predicate silently added to the object language.

Define
\begin{equation}\label{eq:bit}
\Bit(s,j)\ \equiv\
 \exists q<s+1\exists r<E(j)\,
 [s=qE(j+1)+E(j)+r].
\end{equation}
By Lemma~\ref{lem:division}, this says that the remainder modulo
$E(j+1)$ lies in its upper half.

\subsection{Preferences and finite codes}
\begin{definition}[Orders and profiles]\label{def:orders}
A weak order on $[m]$ is a reflexive, total, transitive relation $R$.
Write $a\succ_R b$ for $R(a,b)\land\neg R(b,a)$, and $a\sim_R b$ for
$R(a,b)\land R(b,a)$. A linear order here is a weak order that is
antisymmetric. Its reflexive relation is used in codes, not an
irreflexive strict-order code. Write $\WE_m,\LE_m$ for these two domains.
A profile is an ordered list $(P_i)_{i<n}$ of individual orders.
\end{definition}

Put
\[
 w=m^2,\qquad D=E(w),\qquad L=nw,\qquad B=E(L).
\]
A row has code $r<D$, and a profile has code $p<B$, with
\[
 R_i^p(a,b)=\Bit(p,iw+am+b).
\]
For a comparison formula $R(a,b)$, write $\operatorname{Weak}(R)$ for
\[
 \begin{aligned}
 &(\forall a<m\,R(a,a))\ \land\
 (\forall a,b<m\,[R(a,b)\lor R(b,a)])\\
 &{}\land(\forall a,b,z<m\,[(R(a,b)\land R(b,z))\to R(a,z)]).
 \end{aligned}
\]
Set $\Good(p)\equiv\forall i<n\,\operatorname{Weak}(R_i^p)$.
Define $\Lin(p)$ by $\Good(p)$
and $\forall i<n\forall a,b<m\,(R_i^p(a,b)\land R_i^p(b,a)\to a=b)$.
All profile quantifiers below are additionally bounded by $B$.

A choice table $c<E(mB)$ uses $\Ch(c,p,a)=\Bit(c,mp+a)$.
The metavariable $\mathcal D$ stands for either domain predicate,
$\Good$ or $\Lin$. Write
\[
 \operatorname{Choice}_{\mathcal D}(c)\equiv
 \forall p<B\,[\mathcal D(p)\to
   \exists a<m(\Ch(c,p,a)\land
      \forall b<m(\Ch(c,p,b)\to b=a))].
\]
Only under this guard do we write $c(P)$ for the unique winner. Invalid
profiles have no constraints on the input table.

\subsection{Choice rules and strategic conditions}\label{sec:rules}
Let $\operatorname{Off}_i(p,q)$ mean equality of all rows other than $i$,
expressed by the bounded formula
\[
 \forall j<n\,\forall a,b<m\,[j\ne i\to
            (R_j^p(a,b)\leftrightarrow R_j^q(a,b))].
\]
For $\mathcal D=\Good$ or $\Lin$, define
\begin{align*}
 \SP_{\mathcal D}(c)\equiv
 \forall p,q<B\forall i<n\forall x,y<m\,
 [&\mathcal D(p)\land\mathcal D(q)\land\operatorname{Off}_i(p,q)\\*[-2mm]
 &\land\Ch(c,p,x)\land\Ch(c,q,y)\ \to\ \neg(y\succ_i^p x)],\\
 \Onto_{\mathcal D}(c)\equiv{}&
 \forall a<m\exists p<B\,[\mathcal D(p)\land\Ch(c,p,a)],\\
 P_{\mathcal D}(c)\equiv{}&
 \forall p<B\forall a,b<m\,\bigl[\mathcal D(p)\\*[-2mm]
 &\land(\forall i<n\ a\succ_i^p b)\to\neg\Ch(c,p,b)\bigr],\\
 D_{\mathcal D}(c,d)\equiv{}&
 \forall p<B\forall a,b<m\,
 [\mathcal D(p)\land a\succ_d^p b\to\neg\Ch(c,p,b)].
\end{align*}
Thus $P$ is Pareto for a choice rule, not a requirement to reproduce a
social binary relation. On a valid profile, totality gives
$\neg(a\succ_d^p b)\leftrightarrow R_d^p(b,a)$.
Thus $D_{\mathcal D}(c,d)$ is equivalent to
\[
 \forall p<B\forall b<m\,
 [\mathcal D(p)\land\Ch(c,p,b)\to\forall a<m\,R_d^p(b,a)].
\]
For $\Good$ this says that the winner is a weak maximum for $d$ in
every valid profile. In a linear domain it says that the
winner is the unique top of $d$: for any distinct alternative, totality
and absence of a preferred alternative force the winner's strict
comparison above it. The same $d$ is quantified before all profiles.

Let $\theta_L$ be the universal closure in $n,m,c$ of
\[
 \bigl[n>0\land m\ge3\land c<E(mB)
  \land\operatorname{Choice}_{\Lin}(c)
  \land\SP_{\Lin}(c)\land\Onto_{\Lin}(c)\bigr]
 \ \to\ \exists d<n\,D_{\Lin}(c,d).
\]
Define $\theta_{W,O}$ by replacing $\Lin$ with $\Good$.
Define $\theta_{W,P}$ from $\theta_{W,O}$ by replacing onto with
$P_{\Good}(c)$. There is no assumption that a single fixed priority
resolves all ties of the dictator.
After expansion of the abbreviations, each of these three sentences
is the universal closure of a $\Delta_0(E)$ formula.

\subsection{The Arrow premise}\label{sec:arrow}
For $f<E(wB)$ set $S_p^f(a,b)=\Bit(f,wp+am+b)$.
$TG(f)$ says $\forall p<B\,[\Good(p)\to\operatorname{Weak}(S_p^f)]$.
The Pareto condition on welfare tables is
\[
 \Par(f)\equiv\forall p<B\forall a,b<m\,
 [\Good(p)\land(\forall i<n\ a\succ_i^p b)\to a\succ_p^f b].
\]
Write $\Same(p,q,a,b)$ for
\[
 \forall i<n\,
 [(R_i^p(a,b)\leftrightarrow R_i^q(a,b))
 \land(R_i^p(b,a)\leftrightarrow R_i^q(b,a))].
\]
Independence of irrelevant alternatives (IIA) is the formula
\[
 \begin{aligned}
 \IIA(f)\equiv\forall p,q<B\,\forall a,b<m\,\big[&
  (\Good(p)\land\Good(q)\land\Same(p,q,a,b))\to\\
 &((S_p^f(a,b)\leftrightarrow S_q^f(a,b))\land
   (S_p^f(b,a)\leftrightarrow S_q^f(b,a)))\big].
 \end{aligned}
\]
It records both directed bits of the social comparison. Finally,
\[
 \Dict(f,d)\equiv\forall p<B\forall a,b<m\,
 [\Good(p)\land a\succ_d^p b\to a\succ_p^f b].
\]
The premise is exactly
\begin{equation}\label{eq:arrow}
\begin{split}
\theta_A\equiv\forall n,m,f\,
 [n>0\land m\ge3\land f<E(wB)\land TG(f)\land\Par(f)\land\IIA(f)\\
 \longrightarrow\exists d<n\,\Dict(f,d)].
\end{split}
\end{equation}

\begin{proposition}[Identification of the Arrow premise]\label{prop:alignment}
Let $\theta_A^{\rm pub}$ be equation~(4) of \cite[Section 4.1]{ArrowEA}.
Then $\EA\vdash \theta_A^{\rm pub}\leftrightarrow\theta_A$.
\end{proposition}
\begin{proof}
Both languages have the same successor, strict order, order definition
and doubling equations for $E$. Both write $s\le t$ for $s<St$.
The bounds in the published sentence are $w=m^2$, $L=nw$,
$B=E(L)$, $H=wB$, $T=E(H)$. Thus $T=E(wB)$. Its binary digit formula
has exactly the witnesses $q<s+1$, $r<E(j)$ and the equality
in~\eqref{eq:bit}. For all $i,a,b,m$, distributivity and associativity give
\[
 (im+a)m+b=(im)m+am+b=i(mm)+am+b=iw+am+b.
\]
Equality substitution in the digit formula gives each individual bit in
both directions at the same input code $p$. The social index $wp+am+b$
is identical. In particular the positive and negative literals defining
each strict comparison agree. Applying the three weak-order clauses to the
individual bits gives $\Good$ pointwise. Applying them to social bits
gives the published $\operatorname{SocialGood}$ and our
$\operatorname{Weak}(S_p^f)$ pointwise. Bounded quantification over $p<B$
therefore gives the same $TG$.

For clarity, one propositional rearrangement used for Pareto and dictatorship
is
\[
 U(p)\to\forall a,b<m\,(V(p,a,b)\to W(p,a,b))
 \ \longleftrightarrow\
 \forall a,b<m\,((U(p)\land V(p,a,b))\to W(p,a,b)).
\]
It is valid since $a,b$ are not free in $U$. For IIA apply it with
$U=\Good(p)\land\Good(q)$, $V=\Same(p,q,a,b)$ and $W$ the equivalence
of the two social bits in each direction. The bounded quantifiers for
$p,q$ stay in place. Consequently both antecedents and the predicate
$\Dict(f,d)$ are equivalent at each $n,m,f,d$. The quantifier
$\exists d<n$ remains outside all profile and pair quantifiers in
$\Dict$. Substitution into the implication and universal closure in
$n,m,f$ prove the biconditional. Invalid blocks occur under the same
validity guards in both sentences. No recoding of $p$ or $f$ is involved.
\end{proof}

The reduction below assumes the sentence $\theta_A$. Its proof uses only
that sentence and the arithmetic and order lemmas stated here.

\subsection{Profile replacement}
Write $P[i\leftarrow R]$ for replacement of row $i$, and put
$\Mix(P,Q,k)_i=Q_i$ for $i<k$, $P_i$ otherwise. If the supplied rows
belong to the weak or linear domain, so does the mixed profile.
Elevation and the two refinements will be introduced at their uses;
Appendix~\ref{app:orders} verifies their order properties.

\section{Revealing welfare from linear-domain choice}\label{sec:linear}
The reduction uses choices from pairs to reveal a relation, but its
transitivity comes from choices on triples. The following two
consequences of strategyproofness provide the necessary consistency.

\subsection{Options and winner monotonicity}
\begin{lemma}[Options]\label{lem:options}
Let $c$ be a single-valued rule on either full domain $\LE_m^n$ or
$\WE_m^n$. Strategyproofness is equivalent to
\[
 a\in O_i(P_{-i})\ \to\ c(P)P_i a,
 \qquad
 O_i(P_{-i})=\{c(P[i\leftarrow R]):R\text{ is an allowed row}\}.
\]
\end{lemma}
\begin{proof}
If $a$ is obtained by a report $R$, strategyproofness excludes
$a\succ_{P_i}c(P)$. Totality then gives $c(P)P_i a$.
Conversely, the outcome of any replacement belongs to $O_i(P_{-i})$;
the displayed condition excludes a strict improvement. Replacing the
true report by itself shows that $c(P)$ is an option. The unchanged
other rows show that this set does not depend on the present report of
$i$. For a valid $p<B$, $i<n$ and $a<m$, membership in
$O_i(P_{-i})$ is expressed by
\[
 \exists q<B\,
 [\mathcal D(q)\land\operatorname{Off}_i(p,q)\land\Ch(c,q,a)].
\]
Such a $q$ is exactly a valid profile obtained by replacing row $i$
with an allowed report, possibly the original one.
\end{proof}

\begin{lemma}[Linear winner monotonicity]\label{lem:monotonicity}
Let $c$ be a single-valued strategyproof rule on the full linear domain.
Suppose $P,Q\in\LE_m^n$, $x=c(P)$, and
\[
 \forall i<n\forall y<m\,
 (x\succ_{P_i}y\to x\succ_{Q_i}y).
\]
Then $c(Q)=x$.
\end{lemma}
\begin{proof}
Let $H_k=\Mix(P,Q,k)$. Induct in $k\le n$ on $c(H_k)=x$.
At zero it holds. If $c(H_{k+1})=y\ne x$, the report at row $k$
changes from $P_k$ to $Q_k$. Lemma~\ref{lem:options} in $H_k$
gives $xP_k y$. Because $P_k$ is linear and $x\ne y$, this is
$x\succ_{P_k}y$. The hypothesis gives $x\succ_{Q_k}y$.
In $H_{k+1}$ the voter could report $P_k$ and obtain $x$, so
strategyproofness forbids precisely this strict improvement. Therefore
the winner cannot change. At $k=n$ the profile is $Q$.
The bounded induction formula implementing this argument is written in
Section~\ref{sec:induction}; weak orders are not substituted for linear
orders in this lemma.
\end{proof}

\subsection{Upper menus and revealed welfare}
Surjectivity enters in the next lemma: it supplies a starting winner
inside any nonempty menu. Once the menu is placed above its complement,
strategyproofness prevents the winner from leaving it.

\begin{lemma}[Choice from an upper menu]\label{lem:upper}
Let $c$ be strategyproof and onto on the full linear domain.
If $S\ne\varnothing$ and every voter ranks $S$ strictly above its
complement in $P$, then $c(P)\in S$.
\end{lemma}
\begin{proof}
Fix $a\in S$. Onto gives one profile $Q$ with $c(Q)=a$.
For $H_k=\Mix(Q,P,k)$ induct that $c(H_k)\in S$.
At zero this holds. If the winner changes from $x\in S$ to $y\notin S$
at row $k$, the new true row $P_k$ strictly prefers $x$ to $y$.
Returning to the old row $Q_k$ would obtain $x$, contradicting
strategyproofness at $H_{k+1}$. This proves the induction step and the
assertion at $n$. Only one witness $Q$ for one fixed $a$ was used;
no family of onto witnesses was chosen.
\end{proof}

To query the rule on a menu $S\subseteq[m]$, elevate that menu
above its complement while keeping each internal comparison:
\[
 \Top_S(R)(a,b)\ \leftrightarrow\
 (a\in S\land b\notin S)\ \lor\
 ((a\in S\leftrightarrow b\in S)\land R(a,b)).
\]
Apply the operation row by row to a profile. It preserves the weak or
linear domain and both comparisons within each part, as proved in
Lemma~\ref{lem:operations}. For nonempty $S$ put
$C_P(S)=c(\Top_S(P))$.
\Needspace{9\baselineskip}
\begin{lemma}[Contraction and binary independence]\label{lem:contraction}
Let $c$ be a single-valued, strategyproof, onto rule on the full
linear domain, and let $P$ be linear. For nonempty $S$,
$C_P(S)\in S$. If
$\varnothing\ne A\subseteq S$ and $C_P(S)=x\in A$, then $C_P(A)=x$.
If linear $P,Q$ agree on a distinct pair $a,b$ in every row, then
$C_P(\{a,b\})=C_Q(\{a,b\})$.
\end{lemma}
\begin{proof}
The first assertion is Lemma~\ref{lem:upper}.
For contraction compare $\Top_S(P)$ with $\Top_A(P)$.
An alternative $y\in A$ retains its comparison with $x$.
An alternative $y\in S\setminus A$ is now strictly below $x$.
An alternative $y\notin S$ was below $x$ and stays below $x$.
These three disjoint cases exhaust $[m]$ and verify the hypothesis of
Lemma~\ref{lem:monotonicity}, giving contraction.
For binary independence, let $x=C_P(\{a,b\})$, which belongs to the
pair. Every alternative outside the pair is below $x$ in both elevated
profiles. Inside the pair its comparison with the other element is
unchanged by hypothesis. These cases again verify the monotonicity
hypothesis and give equality of winners. IIA of $c$ has not been assumed.
\end{proof}

\begin{lemma}[Induced welfare]\label{lem:induced}
Let $c$ be a single-valued, strategyproof, onto rule on the full
linear domain. The relation
\[
 G_c(P)(a,b)\ \leftrightarrow\
 a=b\ \lor\ [a\ne b\land C_P(\{a,b\})=a]
\]
is a linear order for every linear $P$, and the resulting welfare rule
satisfies strict Pareto and IIA.
\end{lemma}
\begin{proof}
Reflexivity is explicit. For a distinct pair, the binary winner belongs
to the pair and is unique, so exactly one direction is true. For
transitivity, equalities $a=b$ or $b=z$ reduce the conclusion to a
premise, and $a=z$ reduces it to the diagonal. For three distinct elements
suppose $G_c(P)(a,b)$ and $G_c(P)(b,z)$. The winner of $\{a,b,z\}$ is in this
triple. If it were $b$, contraction to $\{a,b\}$ would contradict
the first premise. If it were $z$, contraction to $\{b,z\}$ would
contradict the second. Hence it is $a$, and contraction to $\{a,z\}$
gives $G_c(P)(a,z)$. This proves all transitivity cases.

If every voter ranks $a$ above $b$, in $\Top_{\{a,b\}}(P)$ every
voter puts $a$ strictly above every other alternative. Apply
Lemma~\ref{lem:upper} with the singleton $\{a\}$ to obtain binary
winner $a$. This is social strict Pareto. Finally the binary
independence in Lemma~\ref{lem:contraction} gives both directions of
IIA; the diagonal is fixed. Thus no case involving a tie in the social
output is being silently assigned.
\end{proof}

For any nonempty menu $S$, $C_P(S)$ is its maximum in $G_c(P)$.
Indeed, $x=C_P(S)$ belongs to $S$, and for $y\in S\setminus\{x\}$ contraction gives
$C_P(\{x,y\})=x$, so $G_c(P)(x,y)$ holds.

\subsection{Transferring a welfare dictator}
The passage back to choice uses strategyproofness again. A welfare
dictator alone is not a hypothesis about how the rule behaves at a
profile before the pair is elevated.

\begin{lemma}[Transfer of the dictator]\label{lem:transfer}
Let $n>0$, $m\ge3$, and let $c:\LE_m^n\to[m]$ be a
single-valued rule on the full linear domain, satisfying
$\SP_{\Lin}(c)$. Define, for every linear $P$,
\[
 G_c(P)(a,b)\ \leftrightarrow\
 a=b\ \lor\ [a\ne b\land c(\Top_{\{a,b\}}(P))=a].
\]
Suppose one fixed $d<n$ satisfies, for every linear $P$ and $a,b<m$,
\[
 a\succ_{P_d}b\ \longrightarrow\
 G_c(P)(a,b)\land\neg G_c(P)(b,a).
\]
Then, for every linear $P$, $c(P)$ is the top of $P_d$.
Surjectivity is not required for this lemma.
\end{lemma}
\begin{proof}
For distinct $x,y$, linearity of $P_d$ supplies exactly one strict
direction. The preservation hypothesis makes $G_c(P)$ true in that
direction and false in the reverse direction. Both relations have the
diagonal, so $G_c(P)=P_d$. This argument does not assume beforehand
that $G_c(P)$ is a linear order.

Fix a linear $P$ and put $b=c(P)$. For $a\ne b$ set
$Q=\Top_{\{a,b\}}(P)$, which is linear by
Lemma~\ref{lem:operations}. If $b\succ_{P_i}y$, then $y\ne b$.
For $y=a$ elevation retains that comparison; for
$y\notin\{a,b\}$ it puts $b$ strictly above $y$.
Thus all hypotheses of Lemma~\ref{lem:monotonicity} hold, including
strategyproofness on the full linear domain, and $c(Q)=b$.
By the definition, $G_c(P)(b,a)$ holds. The equality $G_c(P)=P_d$
and $a\ne b$ give $b\succ_{P_d}a$. This holds for every $a\ne b$
and every linear $P$, with the same fixed $d$.
\end{proof}

\subsection{Applying the Arrow premise}
To apply the weak-order Arrow premise to a linear-domain welfare
rule, break ties by the same numerical priority in every profile:
\[
 \Rfn(R)(a,b)\ \leftrightarrow\
 a\succ_R b\ \lor\ [a\sim_R b\land a\le b].
\]
For weak $R$, this refinement is linear and preserves strict comparisons.
It equals $R$ whenever $R$ is linear (Lemma~\ref{lem:operations}).
Because its priority is fixed, agreement on both bits of a pair is
preserved as well. We apply this refinement row by row to profiles.
A linear-domain welfare rule is read arithmetically
as a table $g<E(wB)$ with validity, Pareto and IIA restricted to linear
inputs. Section~\ref{sec:graphs} constructs the graph of its extension.

\Needspace{8\baselineskip}
\begin{lemma}[Weak Arrow supplies linear Arrow]\label{lem:arrowbridge}
Assume $\theta_A$. A full linear-domain welfare rule with linear output,
strict Pareto, and IIA has a dictator preserving its strict comparisons.
\end{lemma}
\begin{proof}
Given such a rule $G$, define $F(P)=G(\Rfn(P))$ on weak profiles.
Refinement is linear and preserves strict comparisons by
Lemma~\ref{lem:operations}, so $F$ has linear output and strict Pareto.
If two weak profiles agree in both bits of a pair, their numerical
refinements agree on that pair: a strict comparison is unchanged, and
an indifference uses the same numerical priority. IIA of $G$ therefore
gives both bits of IIA for $F$.
Construct its table with the bound $E(wB)$ as detailed in
Section~\ref{sec:graphs}. The sentence $\theta_A$ gives a fixed
$d<n$ preserving all strict comparisons for $F$. On linear profiles
refinement is the identity, so $F(P)=G(P)$. This is the required
dictator of $G$.
\end{proof}

\section{Passing to weak preferences}\label{sec:bridges}
A fixed tie-breaking refinement preserves strict comparisons, but the
proof needs more: it must preserve the choice. The distinction is
visible already with one voter.

\begin{example}[The role of ties]\label{ex:weakmono}
With one voter and alternatives $a,b,c$, choose the voter's weak
maximum using the fixed priority $a,b,c$. This is SP: no alternative
is strictly above the true maximum. It is onto and Pareto.
At $a\sim b\succ c$ it chooses $a$; at $b\succ a\succ c$ it chooses
$b$. Every old strict comparison below $a$ (only $a\succ c$) persists.
Thus Lemma~\ref{lem:monotonicity} would be false on weak preferences.
The next lemma instead uses a refinement that favours the current
winner within its own indifference class in each voter's order.
\end{example}

For $b<m$ define the priority
\[
 a\preceq_b y\ \leftrightarrow\
 a=y\ \lor\ a=b\ \lor\ (y\ne b\land a<y),
\]
and the refinement
\[
 \Rfn_b(R)(a,y)\ \leftrightarrow\
 a\succ_R y\ \lor\ [a\sim_R y\land a\preceq_b y].
\]
It places $b$ first in its own indifference class and uses numerical
priority for the remaining comparisons within classes. For weak $R$,
Lemma~\ref{lem:operations} proves that the refinement is linear and
preserves all strict comparisons. This preservation and the
winner-first priority give
\[
 \forall y<m\,[(bRy\land y\ne b)\to b\succ_{\Rfn_b(R)}y].
\]
Indeed, $bRy$ with $y\ne b$ is either strict or an indifference
resolved in favour of $b$. In the following lemma $b$ is the actual winner.

\begin{lemma}[Winner-preserving refinement]\label{lem:winnerrefine}
Let $c$ be a single-valued strategyproof rule on the full weak domain
and let $b=c(P)$.
Replacing row $i$ by $\Rfn_b(P_i)$ preserves the winner $b$.
Refining all rows in this fashion also preserves it.
\end{lemma}
\begin{proof}
Let $y$ be the winner after the single replacement, and suppose
$y\ne b$. Strategyproofness at the original profile forbids
$y\succ_{P_i}b$, so totality gives $bP_i y$.
The refinement property above gives $b\succ_{\Rfn_b(P_i)}y$.
At the new profile, reporting the old row would regain $b$, a forbidden
manipulation.
Thus $y=b$.
For all rows let $Q=\Rfn_b(P)$, obtained directly row by row, and
use $H_k=\Mix(P,Q,k)$. The preceding argument applies at step $k$
because its old row is $P_k$ and its winner is still $b$.
Induction in $k\le n$ gives $c(Q)=b$. This uses a fixed $Q<B$,
not a code for a sequence of unbounded length.
\end{proof}

\begin{proposition}[Linear GS supplies the weak versions]\label{prop:weakbridge}
The theory proves $\theta_L\to\theta_{W,O}$ and
$\theta_{W,O}\to\theta_{W,P}$.
\end{proposition}
\begin{proof}
For the first implication take weak-domain $c$, onto and strategyproof.
For a fixed $a<m$, onto supplies a weak $P$ choosing $a$.
Lemma~\ref{lem:winnerrefine} produces a linear profile choosing $a$.
Thus the restriction of $c$ to the linear domain is onto. It is
strategyproof because its deviations form a subset of the weak-domain
deviations. The same code $c<E(mB)$ represents the restriction because
the linear-domain predicates test only linear profile blocks.
Apply $\theta_L$ to $c$ and obtain one $d$.
For an arbitrary weak $P$, put $b=c(P)$ and $Q=\Rfn_b(P)$.
The winner remains $b$. If $a\succ_{P_d}b$ held, refinement would
preserve it in $Q_d$, contradicting the fact that $b$ is the top of
$Q_d$. This proves the weak maximum condition for the same $d$.

For the second implication, assume Pareto and fix $a<m$.
By comprehension on $L$ bits, form the unanimous profile $p<B$ with
\[
 R_i^p(x,y)\ \leftrightarrow\
 [x=y\lor x=a\lor(y\ne a\land x<y)]
 \qquad(i<n,\ x,y<m).
\]
Each row is the linear priority $\preceq_a$. For every $b\ne a$ the comparison
$a\succ b$ is unanimous, so Pareto excludes choosing $b$.
The unique winner must be $a$. This proves onto and allows us to apply
$\theta_{W,O}$.
\end{proof}

\section{Bounded implementation of the reduction}\label{sec:graphs}
The arithmetic task has two parts: prescribe the bits of each
auxiliary object by a fixed bounded formula, and prove that the resulting
code lies below the bound used in the relevant sentence. Binary
comprehension (Lemma~\ref{lem:comprehension}) performs the first task;
the bounds $L$ and $wB$ on the numbers of positions give the profile and
welfare codes. For lists, the block-entry graph~\eqref{eq:block}
supplies the reading convention before bounded selection and scanning
are used in Section~\ref{sec:indexed}. Those constructions are justified
in Lemmas~\ref{lem:selection} and~\ref{lem:scan}.

We first realize the profile operations and the welfare table, then
display the induction matrices used by the strategic argument.
The quantifiers over profiles in Sections~\ref{sec:linear}--\ref{sec:bridges}
all have the common bound $B$.
The graph of an update is equality of its prescribed bits:
\[
 R_j^q(a,b)\leftrightarrow
 [(j=i\land\Bit(r,am+b))\lor(j\ne i\land R_j^p(a,b))].
\]
Add $p,q<B,r<D,i<n$ and universal bounds $j<n,a,b<m$.
The full graph of the mixture is
\[
 \begin{aligned}
 \Mix(p,q,k,h)\equiv{}& p,q,h<B\land k\le n\\
 &{}\land\forall i<n\forall a,b<m\,\bigl[R_i^h(a,b)\leftrightarrow\\
 &\qquad[(i<k\land R_i^q(a,b))\lor(k\le i\land R_i^p(a,b))]\bigr].
 \end{aligned}
\]
The formulas for Top and Ref in Lemma~\ref{lem:operations} prescribe
their bits in the same way. A specification of bits at $(i,a,b)$ is
a single formula of the position $j<L$: bind $i<n,a,b<m$ and impose
$j=iw+am+b$. Lemma~\ref{lem:addresses} shows that there is a unique
triple. All operations have fixed $\Delta_0(E)$ graphs and
unique output below $B$, by Lemma~\ref{lem:comprehension} on $L$ bits.
For valid inputs the order operations have the validity properties
proved in Lemma~\ref{lem:operations}. Row replacement and Mix preserve
validity when the supplied rows belong to the required domain.
A menu is a mask $s<E(m)$; singleton, pair
and triple masks exist by comprehension with prescribed membership.

For a linear-domain $c$, the weak-domain social table used in
Lemma~\ref{lem:arrowbridge} can be constructed directly. For valid
$p$ and distinct $a,b$, its bit is given by
\begin{equation}\label{eq:fbit}
\begin{split}
 \Psi(p,a,b)\equiv{}&\exists q,t<B\exists s<E(m)\,
 [\Rfn(p,q)\land\operatorname{PairMask}(s,a,b)\\
 &\land\Top_s(q,t)\land\Ch(c,t,a)].
\end{split}
\end{equation}
Here $\operatorname{PairMask}$ says
$\forall j<m[\Bit(s,j)\leftrightarrow(j=a\lor j=b)]$.
All witnesses are bounded by displayed terms, and Ref, Top and the
winner are unique on the relevant domains. To specify all bits, put
\[
 \begin{aligned}
 \Phi(p,a,b)&\equiv\neg\Good(p)\lor a=b
   \lor[\Good(p)\land a\ne b\land\Psi(p,a,b)],\\
 \widehat\Phi(j)&\equiv\exists p<B\exists a,b<m\,
 [j=wp+am+b\land\Phi(p,a,b)].
 \end{aligned}
\]
Lemma~\ref{lem:addresses} gives unique coordinates $p,a,b$ for each
$j<wB$. For valid $p$, $\Phi(p,a,b)$ gives exactly
$G_c(\Rfn(p))(a,b)$. Every bit on an invalid profile is one.
Lemma~\ref{lem:comprehension} on the fixed formula $\widehat\Phi$
yields
\[
 \exists!f<E(wB)\ \forall j<wB\,
 [\Bit(f,j)\leftrightarrow\widehat\Phi(j)],
\]
with the bound required in $\theta_A$.
For a separately given linear welfare table $g<E(wB)$, the extension
in Lemma~\ref{lem:arrowbridge} is instead given, on valid $p$, by
$\exists q<B[\Rfn(p,q)\land\Bit(g,wq+am+b)]$;
the same comprehension bound applies.

\subsection{The induction matrices}\label{sec:induction}
The voter-by-voter arguments in Sections~\ref{sec:linear} and
\ref{sec:bridges} use the following three bounded inductions, with the
displayed parameters fixed. In the first two, both endpoint profiles
are linear. In the third, both are weak and the final profile is linear.
In each case Mix preserves the relevant domain, so all the intermediate
profiles are valid for the corresponding strategyproofness condition.
For linear winner monotonicity the formula is
\begin{equation}\label{eq:indmono}
 k\le n\ \to\ \exists h<B\,[\Mix(p,q,k,h)\land\Ch(c,h,x)].
\end{equation}
For the upper-menu argument it is
\begin{equation}\label{eq:indupper}
\begin{split}
 k\le n\ \to\ \exists h<B\,[\Mix(q,p,k,h)\\
 \land\exists x<m(\Bit(s,x)\land\Ch(c,h,x))].
\end{split}
\end{equation}
For winner-preserving refinement it is
\begin{equation}\label{eq:indref}
 k\le n\ \to\ \exists h<B\,[\Mix(p,q,k,h)\land\Ch(c,h,b)].
\end{equation}
In~\eqref{eq:indref}, first fix the unique $q<B$ with
$\Rfn_b(p,q)$, and then use it as a parameter. Each graph and Ch is
a bounded formula when expanded. In~\eqref{eq:indupper}, $s<E(m)$
is the fixed nonempty menu. Parameters such as $c$ and $f$ are numbers,
not second-order functions. Bounded comprehension is applied separately
to each fixed bit formula; it is not a uniform truth evaluator for
formulas supplied as data.

\begin{theorem}[Relative table reduction]\label{thm:table}
\[
 \EA\vdash\theta_A\to
       (\theta_L\land\theta_{W,O}\land\theta_{W,P}).
\]
\end{theorem}
\begin{proof}
For a linear table satisfying its hypotheses,
Lemmas~\ref{lem:monotonicity}--\ref{lem:induced} construct a linear
welfare rule with Pareto and IIA. Lemma~\ref{lem:arrowbridge}, using
the table constructed in Section~\ref{sec:graphs} from~\eqref{eq:fbit},
applies $\theta_A$ and supplies its dictator.
Lemma~\ref{lem:transfer} yields $\theta_L$.
Proposition~\ref{prop:weakbridge} yields both weak statements.
The arithmetic lemmas, bounded graph constructions, and
matrices~\eqref{eq:indmono}--\eqref{eq:indref} justify every construction
and induction inside the stated theory. All remaining reasoning is
first-order logic with bounded witnesses. Thus the conclusion is a
relative provability claim, rather than merely a classical implication
between unspecified finite structures.
\end{proof}

\section{Finite indexed presentations}\label{sec:indexed}
\subsection{Data and axioms}
The distinction between profiles and their indices matters when ties
are permitted. We keep both index bounds as explicit parameters.
Fix $K,J\ge1$. A presentation consists of
\[
 A<E(nK),\qquad F<E(LJ),\qquad C<E(mJ).
\]
Row $A_s$, $s<K$, is a mask of voters; row $F_j$, $j<J$, is a valid
weak profile. Table $C$ has exactly one winner $C_j<m$ at each index.
Duplicate coalition masks and duplicate profiles are permitted.
No extensionality axiom is imposed on $C$. Explicitly,
$v\in A_s$ abbreviates $\Bit(A,ns+v)$ and
$R_v^{F_j}(a,b)$ abbreviates $\Bit(F,Lj+vw+am+b)$.
A profile block has width $L$ and thus decodes to a number below $B$.
The winner $C_j$ is the unique $a<m$ with $\Bit(C,mj+a)$.

$\operatorname{Alg}(A)$ requires a row equal to $[n]$, and, for every
row, a complement row and, for every pair of rows, a union row, all
with indices below $K$. Equality means equality of their $n$ membership
bits. The formulas for these witnesses use, respectively, the truth
predicate, the negation of a given membership bit, and the disjunction of
two given membership bits, universally in $v<n$.
$\operatorname{At}(A)$ requires
$\forall v<n\exists s<K(A_s=\{v\})$.
Intersections and the empty row follow by complement and union.

Write the equality of the $v$th rows of $F_j,F_k$ as
\[
 \operatorname{Eq}(j,k,v)\equiv
 \forall a,b<m\,[R_v^{F_j}(a,b)\leftrightarrow R_v^{F_k}(a,b)].
 \]
Using strict comparisons of these rows as in Section~\ref{sec:theory},
the three individual predicates are
\[
 \begin{aligned}
 \SP_{\mathrm{idx}}\equiv{}&
 \forall j,k<J\forall v<n\forall a,b<m\,\bigl[
 \Bit(C,mj+a)\land\Bit(C,mk+b)\\
 &\qquad{}\land(\forall u<n\,[u\ne v\to\operatorname{Eq}(j,k,u)])
 \to\neg(b\succ_{F_j(v)}a)\bigr],\\
 P_{\mathrm{idx}}\equiv{}&
 \forall j<J\forall a,b<m\,[
 (\forall v<n\ a\succ_{F_j(v)}b)\to\neg\Bit(C,mj+b)],\\
 D_{\mathrm{idx}}(C,d)\equiv{}&
 \forall j<J\forall a,b<m\,[a\succ_{F_j(d)}b\to\neg\Bit(C,mj+b)]
 \qquad(d<n).
 \end{aligned}
\]
The individual strategyproofness condition includes pairs of indices
representing exactly the same profile. The coalitional version is
\[
 \begin{aligned}
 \CSP_{\mathrm{idx}}\equiv{}&
 \forall j,k<J\forall s<K\forall a,b<m\,\bigl[
 (\exists v<n\ v\in A_s)\land\Bit(C,mj+a)\land\Bit(C,mk+b)\\
 &\qquad{}\land(\forall v<n\,[v\notin A_s\to\operatorname{Eq}(j,k,v)])\\
 &\qquad{}\to\neg(\forall v<n\,[v\in A_s\to b\succ_{F_j(v)}a])\bigr].
 \end{aligned}
\]
This uses strict improvement by \emph{every} coalition member, not the
different convention ``weak improvement by all and strict by one.''

\begin{lemma}[Every voter mask is represented]\label{lem:fullalgebra}
$\operatorname{Alg}(A)\land\operatorname{At}(A)$ implies
$\forall s<E(n)\exists k<K(A_k=s)$ in $\EA$.
\end{lemma}
\begin{proof}
With $A,K,n$ fixed, induct in $t$ on
\[
 t\le n\ \to\
 \forall s<E(n)\,[
   (\forall v<n\,[t\le v\to\neg\Bit(s,v)])
            \to\exists k<K\,\operatorname{Bl}(A,n,k,s)].
\]
The block equality is equivalent to equality of the $n$ mask bits.
At zero, bit extensionality gives $s=0$. The full row and its
complement are represented by $\operatorname{Alg}(A)$, so the empty
mask has an index. At $t<n$, consider a mask supported below $t+1$.
Remove its bit $t$ by comprehension. The resulting mask is supported
below $t$ and is represented by the induction hypothesis. If the
removed bit was zero, it is the original mask. If it was one, union
with an atomic row $\{t\}$ represents the original mask. Equality in
both cases follows bit by bit; all bits at least $t+1$ remain zero.
At $t=n$ the support condition is vacuous.
\end{proof}

\subsection{Quasi-partitions and coverage}
By Lemma~\ref{lem:scan} with $h=w,H=D$, there is an increasing
enumeration $U_0,\ldots,U_{t-1}$ of all valid weak rows, with
$1\le t\le D$ and code $u<E(wD)$. It is nonempty because the all-one
row is weak. A permutation of these rows has $t$ entries, all weak, with
each weak row occurring exactly once. Formally let $W_m(r)$ be
$\operatorname{Weak}((a,b)\mapsto\Bit(r,am+b))$, with $r<D$.
For $1\le t\le D$ require
$\forall r<D\,[W_m(r)\leftrightarrow \exists i<t\,\operatorname{Bl}(u,w,i,r)]$,
no two positions $i,i'<t$ holding the same value $r<D$, and
$\operatorname{Bl}(u,w,i,0)$ for all $t\le i<D$. The graph
$\operatorname{Bl}$ is \eqref{eq:block}. All positions of width $w$
hold values below $D$ by that graph. For a coalition-index list $s$
of length $1\le\ell\le t$, require
$\forall i<\ell\,\exists k<K\,\operatorname{Bl}(s,K,i,k)$ and zero
blocks for $\ell\le i<D$. In these and the subsequent formulas the
predecessor of a positive $v$ is eliminable by a witness $b<v$ with
$Sb=v$.

For a permutation $U$ and a nonempty list $s$ of $\ell\le t$ coalition
indices, define the profile
\begin{equation}\label{eq:qp}
 QP(U,s)(v)=
 \begin{cases}
 U_i,&\text{if there is exactly one }i<\ell-1\text{ with }v\in A_{s(i)},\\
 U_{\ell-1},&\text{otherwise.}
 \end{cases}
\end{equation}
The last coalition entry is not inspected by this definition.
Overlaps and failure of coverage are allowed.

Set $U_b=E(wD)$ and $S_b=E(KD)$. Full-length $\operatorname{QPE}_b$
says, for all $1\le t\le D$, $u<U_b$, $s<S_b$, that if $u$ is a
permutation of the weak rows of length $t$ and $s$ consists of $t$
indices below $K$ in blocks of width $K$, with later blocks zero, then
$QP(U,s)=F_j$ for some $j<J$. To compute the bits of $QP(U,s)$, let
$\ell$ be the list length, so $\ell=t$ in $\operatorname{QPE}_b$.
Set $\lambda=\ell-1$ and let $H(v,i)$ mean
$\exists k<K\,[\operatorname{Bl}(s,K,i,k)\land\Bit(A,nk+v)]$.
Write $H^*(v,i)$ for
$H(v,i)\land\forall j<\lambda\,[H(v,j)\to j=i]$.
The bit at $(v,a,b)$ is
\[
 \begin{aligned}
 &\exists i<\lambda\,\exists r<D\,
    [H^*(v,i)\land\operatorname{Bl}(u,w,i,r)\land\Bit(r,am+b)]\\
 &{}\lor
 [(\forall i<\lambda\,\neg H^*(v,i))\land
  \exists r<D\,(\operatorname{Bl}(u,w,\lambda,r)\land\Bit(r,am+b))].
 \end{aligned}
\]
Every row is one of the valid $U_i$. Its profile code exists below $B$
by comprehension. Equality to $F_j$ tests these $L$ bits against the
block at $j$ in $F$, or equivalently requires that block's decoded value
to equal the constructed profile.

\Needspace{8\baselineskip}
\begin{lemma}[Full and short quasi-partitions]\label{lem:padding}
If an empty coalition row is available, requiring this embedding for
all lengths $1\le\ell\le t$ is equivalent to requiring it only for
length $t$, provided all permutations are allowed.
\end{lemma}
\begin{proof}
One implication restricts the allowed length. For the other take a
short list with $\ell<t$. Exchange positions $\ell-1$ and $t-1$ in
$U$. Keep the first $\ell-1$ coalition indices and put an index of the
empty coalition at all other positions of a length-$t$ list.
Among its first $t-1$ positions, a voter has the same zero, one or
multiple memberships as in the first $\ell-1$ old positions.
A unique membership gives the unchanged $U_i$, $i<\ell-1$.
Otherwise the new default is the old $U_{\ell-1}$, by the exchange.
Thus all rows of QP are unchanged, including when $\ell=1$ or
memberships overlap. For $\ell=t$ use the original data. Lists and
the exchange are constructed by bounded comprehension.
\end{proof}

\begin{lemma}[Coverage equivalence]\label{lem:coverage}
Under $\operatorname{Alg}(A)\land\operatorname{At}(A)$,
$\operatorname{QPE}_b$ is equivalent in $\EA$ to
\[
 \Cov(F)\equiv\forall p<B\,[\Good(p)\to\exists j<J(F_j=p)].
\]
\end{lemma}
\begin{proof}
Given $p$ valid, use the increasing enumeration $U$ above. For each
$i<t$, the voter mask $M_i$ defined by $p_v=U_i$ exists by
comprehension on $n$ positions. The masks are disjoint and cover $[n]$,
because each valid row occurs exactly once in $U$.
Lemma~\ref{lem:fullalgebra} gives an index below $K$ for each mask.
Use Lemma~\ref{lem:selection} with
\[
 \psi(i,k)\equiv k<K\land
 \forall v<n\,[v\in A_k\leftrightarrow p_v=U_i]
\]
to choose the least indices. This directly builds $s<E(KD)$, with
unused entries zero; it need not first assemble a separate list of
masks. Equation~\eqref{eq:qp} ignores the last selected coalition
index, so any index below $K$ would give the same profile in that position.
A voter with row $U_i$, $i<t-1$, belongs uniquely to coalition
$i$ among the first $t-1$ entries. A voter in the last fibre belongs
to none of these entries. In both cases~\eqref{eq:qp} gives its exact
row of $p$. QPE therefore gives a representative $j<J$.

Conversely, every QP profile is valid since each row is a valid $U_i$.
Construct its $L$ bits by comprehension, giving a code below $B$.
Coverage provides its representative below $J$. This direction needs
neither atomicity nor algebra closure; they were needed only for the
forward direction.
\end{proof}

\subsection{Sections, duplicates, and dictatorship}
\begin{lemma}[Universal indifference at duplicate profiles]\label{lem:duplicates}
Under $\SP_{\mathrm{idx}}$, $F_j=F_k$ implies
$C_j\sim_{F_j(v)}C_k$ for every voter $v<n$.
\end{lemma}
\begin{proof}
The profiles agree outside each fixed $v$. Apply SP to $(j,k)$ and
to $(k,j)$. The two true rows are identical; both possible strict
improvements between $C_j,C_k$ are excluded. Totality of that row
then implies both weak comparisons. On a linear row this forces equality
of the two alternatives, but on a weak row it need not.
\end{proof}
Example~\ref{ex:duplicate} exhibits the possible difference of choices.

Under coverage define
\[
 \operatorname{Rep}(p,j)\equiv
 \Good(p)\land j<J\land F_j=p\land\forall k<j(F_k\ne p).
\]
Each valid $p$ has one such $j$ by bounded minimization.
Define $\alpha(C)(p)=C_j$ for that $j$ and use winner zero on invalid
$p$. Define $\beta(c)_j=c(F_j)$ in the other direction.
The bit $(p,a)$ of $\alpha(C)$ is
\[
 (\neg\Good(p)\land a=0)\ \lor\
 \exists j<J\,[\operatorname{Rep}(p,j)\land\Bit(C,mj+a)].
\]
The bit $(j,a)$ of $\beta(c)$ is
$\exists p<B\,[\operatorname{Bl}(F,L,j,p)\land\Ch(c,p,a)]$.
Comprehension gives their codes below $E(mB)$ and $E(mJ)$, respectively.
For each valid $p$, the representative and its winner are unique, so
$\alpha(C)$ satisfies $\operatorname{Choice}_{\Good}$.
If $c$ satisfies $\operatorname{Choice}_{\Good}$, the unique valid
profile in each block of $F$ has exactly one winner under $c$.
Thus $\beta(c)$ is univalued at every index.
An optional full list of representatives fits below $E(JB)$ by using
blocks of width $J$ and zero on invalid profiles.

\Needspace{10\baselineskip}
\begin{lemma}[Axiom preservation]\label{lem:section}
Assume a valid presentation and coverage, so that $\alpha$ is defined.
It preserves Pareto and individual strategyproofness from the indexed
rule to the full weak-domain table.
It preserves coalitional strategyproofness to every nonempty voter
mask when all masks are represented. The reverse map $\beta$ preserves
the same axioms. For valid profiles $\alpha\beta(c)=c$.
\end{lemma}
\begin{proof}
If $p,q$ agree outside $v$, their least representatives $j,k$ have
exactly those profiles, so SP on $j,k$ excludes the same strict
improvement for $\alpha(C)$. For Pareto, a unanimous strict comparison
at $p$ is exactly that comparison at its representative $j$ and excludes
the same lower winner. For a nonempty mask $S$, its assumed representation supplies an
index below $K$ (Lemma~\ref{lem:fullalgebra} provides this hypothesis
under Alg and At); agreement outside $S$ and the
improvement condition are then those of CSP on the representatives.
For $\beta$, substitute $p=F_j,q=F_k$ in the respective table axioms;
each row is valid by the presentation assumptions. Finally at the
representative of $p$ the choice of $\beta(c)$ is $c(p)$, proving
$\alpha\beta(c)=c$ on valid inputs. The behaviour of $\beta\alpha$ on duplicated profiles is described
by Lemma~\ref{lem:duplicates}.
\end{proof}
Example~\ref{ex:sectiononto} explains why surjectivity alone would not
be preserved by an arbitrary section. Pareto is the hypothesis used
here to obtain the full weak-domain conclusion.

\begin{lemma}[The same dictator in both presentations]\label{lem:indexdict}
Assume coverage and $\SP_{\mathrm{idx}}$. For any fixed $d<n$,
$D_{\Good}(\alpha(C),d)$ is equivalent to $D_{\mathrm{idx}}(C,d)$.
\end{lemma}
\begin{proof}
A dictator of the indexed rule dictates each representative and hence
dictates the table. This direction uses coverage and the validity of
the presentation. Conversely let the table be dictated by $d$.
Fix $j$ and let $k$ be the least representative of $p=F_j$.
By $\SP_{\mathrm{idx}}$ and Lemma~\ref{lem:duplicates},
$C_j\sim_{p_d}C_k$.
If some $a\succ_{p_d}C_j$ existed, Lemma~\ref{lem:strict} would imply
$a\succ_{p_d}C_k$. But $C_k=\alpha(C)(p)$ is a weak maximum for $d$.
This contradiction proves maximality of $C_j$. The argument fixes $d$
before $j$, so it proves a global dictator rather than one varying with
the index.
\end{proof}

Let $\theta_{\mathrm{idx}}$ be the universal closure in
$n,m,K,J,A,F,C$ of the following implication: the bounds and validity
conditions of this section, $n>0,m\ge3,K,J>0$,
$\operatorname{Alg},\operatorname{At},\operatorname{QPE}_b$,
$P_{\mathrm{idx}}$ and $\SP_{\mathrm{idx}}$ imply
$\exists d<n\,D_{\mathrm{idx}}(C,d)$.
All these guards, including unique choice and validity of every $F_j$,
are part of this sentence.

\begin{theorem}[Relative indexed reduction]\label{thm:indexed}
The theory proves $\theta_A\to\theta_{\mathrm{idx}}$.
The same conclusion holds with $\CSP_{\mathrm{idx}}$ replacing
$\SP_{\mathrm{idx}}$ in its antecedent.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:coverage} gives coverage. Lemma~\ref{lem:section}
constructs a full weak table with Pareto and SP. Apply
Theorem~\ref{thm:table} under $\theta_A$ to obtain a fixed $d$.
Lemma~\ref{lem:indexdict} returns that individual to every index.
The indexed construction uses the coding lemmas in
Appendix~\ref{app:coding} and the explicit mask induction in
Lemma~\ref{lem:fullalgebra}.
For the coalitional version, At provides a row $\{v\}$ for each $v$.
It is nonempty, and CSP for it is exactly the required SP implication.
The stronger converse assertion SP implies CSP is unnecessary and is
not appealed to here.
\end{proof}

\subsection{Uniform representation maps}\label{sec:maps}
The indexed reduction uses coverage and a section of the profile
presentation. Uniform maps record a further aspect of its representation:
$\mu$ selects coalition indices for comparison masks, and $e$ selects
profile indices for quasi-partitions. They serve to compare the finite
data with presentations carrying such maps; neither is used to obtain
the dictator in Theorem~\ref{thm:indexed}. Their separate hypotheses
are stated below so that representation and embedding remain distinct.

\Needspace{18\baselineskip}
\begin{lemma}[Uniform maps with explicit bounds]\label{lem:maps}
Fix $n>0$, $m\ge3$, $K,J\ge1$, $w=m^2$, $D=E(w)$ and $L=nw$.
Let $A<E(nK)$ be a list of voter masks and let $F<E(LJ)$ list
valid weak profiles. Set $U_b=E(wD)$, $S_b=E(KD)$, and $Z=DU_bS_b$.
\begin{enumerate}[label=(\roman*)]
\item Assume that every comparison mask is represented below $K$:
\[
 \forall j<J\ \forall a,b<m\ \exists k<K\ \forall v<n\,
 [v\in A_k\leftrightarrow R_v^{F_j}(a,b)].
\]
Then there is $\mu<E(KJw)$ whose width-$K$ entry at $jw+am+b$
is an index $k<K$ representing that mask.
In particular, $\operatorname{Alg}(A)\land\operatorname{At}(A)$
suffices for this representation hypothesis.
\item Assume the full-length condition $\operatorname{QPE}_b$
for these $A,F$, with exactly the permutation and list guards defined
above. Then there is $e<E(JZ)$ whose width-$J$ entry at
\[
 r=((t-1)U_b+u)S_b+s<Z,
 \qquad 1\le t\le D,\quad u<U_b,\quad s<S_b,
\]
is an index $j<J$ with $F_j=QP(U,s)$ whenever $(t,u,s)$ is valid,
and is zero otherwise. Conversely, existence of a map with these
properties implies $\operatorname{QPE}_b$.
This part requires neither Alg nor At. If an empty coalition row is
available, short lists may first be normalized by
Lemma~\ref{lem:padding}; that extra condition is not needed for the
full-length map itself.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), fix $j<J,a,b<m$. The prescribed mask exists below $E(n)$
by Lemma~\ref{lem:comprehension} on $n$ positions. Under the stated
representation hypothesis, least selection supplies a $k<K$ representing
it. If Alg and At are assumed instead, Lemma~\ref{lem:fullalgebra}
supplies such a $k$ for this mask. Thus they are sufficient conditions,
not asserted to be necessary.

The positions $jw+am+b$ enumerate exactly $[Jw]$: division by $w$
recovers $j<J$ and a remainder below $w=m^2$, and division of that
remainder by $m$ recovers $a,b<m$. Apply
Lemma~\ref{lem:selection} on $Jw$ positions to the bounded relation
that says that $k<K$ represents the corresponding comparison mask.
It gives $\mu<E(KJw)$ in binary blocks of width $K$.
Each selected value is below $K\le E(K)$ and hence fits in its block.
Neither QPE nor a choice rule is used.

For (ii), every $r<Z$ has a unique displayed triple. Indeed, divide
$r$ by $S_b$ to obtain $s<S_b$ and a quotient $q<DU_b$;
divide $q$ by $U_b$ to obtain $t-1<D$ and $u<U_b$.
Conversely each displayed triple gives $r<Z$, using
$q<DU_b$ and $s<S_b$. These divisions are available by
Lemma~\ref{lem:division}.

For a valid triple, $QP(U,s)$ is a weak profile with a code below $B$.
The assumed QPE condition gives a representative $j<J$; choose the
least such $j$. For an invalid triple choose zero, which is below $J$
because $J\ge1$. The entry can also be zero for a valid triple whose
least representative is $0$. The tuple guards determine validity by a
bounded formula, and equality of the represented profile is likewise
bounded. Lemma~\ref{lem:selection} on $Z$ positions
therefore produces $e<E(JZ)$ in binary blocks of width $J$.
Its entries fit because $j<J\le E(J)$.
Every selection witness has the pre-existing bound $J$; no selection
from arbitrary unbounded indices occurs. Conversely, for any valid
triple the entry of such an $e$ supplies the representative below $J$
required by QPE. If a short list is to be queried, the additional
empty-row hypothesis permits the normalization in
Lemma~\ref{lem:padding}, without changing its QP profile or these bounds.
\end{proof}

\section{The absolute theorem and its scope}\label{sec:scope}
\begin{theorem}[Finite Gibbard--Satterthwaite in elementary arithmetic]
\label{thm:absolute}
The four sentences in \eqref{eq:absolute} are theorems of $\EA$. In the indexed
conjunct, $\CSP_{\rm idx}$ may replace $\SP_{\rm idx}$, with strict
improvement required for every member of a nonempty represented coalition.
The graph translations hold in $I\Delta_0+\mathrm{exp}$.
\end{theorem}
\begin{proof}
Theorem~4.4 of \cite{ArrowEA} gives an $\EA$ proof of
$\theta_A^{\rm pub}$. By Proposition~\ref{prop:alignment} the same theory
proves $\theta_A$. Independently, Theorems~\ref{thm:table}
and~\ref{thm:indexed} prove \eqref{eq:main}. Apply modus ponens and
conjunction introduction in $\EA$. For the coalitional variant use the
represented singletons in Theorem~\ref{thm:indexed}. The interpretation
of Section~\ref{sec:language} gives the last assertion.
\end{proof}
The first conjunct supplies a single voter whose top is selected
throughout the full linear domain. In the next two conjuncts, that
voter's strict preference for $a$ over $b$ rules out $b$, with freedom
inside a top tie. For the indexed theorem the voter is also fixed
before the index. Section~\ref{sec:indexed} proved equivalence of
the dictatorship predicates at each particular voter for a rule and its
section. The conjunction in \eqref{eq:absolute} quantifies the electorates
and rules in its four sentences separately.

For indexed data the proof factors through coverage. Closure of the
coalition algebra, representation of every singleton and the embedding
condition establish coverage for the particular class of presentations
in $\theta_{\rm idx}$. If coverage is supplied directly, the section,
duplicate and dictator arguments already apply. This isolates what the
representation assumptions contribute to the conclusion.

A finite presentation can be repeated periodically by taking remainders
modulo $K,J$. Conversely an unrestricted sequence of indices may postpone
the first representative of a profile arbitrarily far, even with one voter
and three alternatives (Proposition~\ref{prop:delay}). The numerical
inputs $K,J$ therefore matter when comparing this result with indexed
societies in \cite{Eastaugh,EastaughSlides}. An elementary upper bound
for the four sentences leaves open the weakest sufficient base theory
and the cost of extracting finite bounds from other representations.
The proofs here give a conventional arithmetical derivation. They do not
include a machine-checked derivation in the first-order theory.

\appendix
\section{Order operations}\label{app:orders}
We verify the order properties used for elevation, fixed refinement
and refinement in favour of a specified alternative. These are
relational arguments; their numerical realizations are given in
Section~\ref{sec:graphs}.

\begin{lemma}[Strict and indifferent comparisons]\label{lem:strict}
In a weak order, $a\succ b$ and $bRc$ imply $a\succ c$;
$aRb$ and $b\succ c$ imply $a\succ c$.
Indifference is an equivalence relation, and
$a\succ b$, $b\sim c$ imply $a\succ c$.
\end{lemma}
\begin{proof}
In the first assertion, transitivity gives $aRc$. If $cRa$, then
$bRcRa$ gives $bRa$, contradicting $a\succ b$.
In the second, $aRbRc$ gives $aRc$; if $cRa$, then $cRaRb$ gives
$cRb$, contradicting $b\succ c$. Reflexivity and symmetry of
indifference follow from its definition; transitivity follows by applying
transitivity of $R$ in both directions. The last assertion is the first
one, since $b\sim c$ supplies $bRc$. These arguments include coincident
elements whenever the hypotheses are consistent.
\end{proof}

\begin{lemma}[Lexicographic refinement]\label{lem:lex}
If $R,S$ are weak orders, then
\[
 \Lex(R,S)(a,b)\ \leftrightarrow\
 a\succ_R b\ \lor\ [a\sim_R b\land S(a,b)]
\]
is a weak order. It is linear if $S$ is linear.
\end{lemma}
\begin{proof}
The diagonal holds because both factors are reflexive.
For any pair, either $R$ is strict in one direction and that direction
is chosen, or the pair is tied in $R$ and totality of $S$ supplies a
direction. Suppose $a\Lex b\Lex c$. Both comparisons imply
$aRbRc$, so $aRc$. If $\neg cRa$, the strict part of $R$ gives
$a\Lex c$. If $cRa$, then $bRcRa$ and $cRaRb$ show that all three
elements are tied in $R$. The two premises must therefore use $S(a,b)$
and $S(b,c)$. Their consequence $S(a,c)$ gives $a\Lex c$.
If both directions of Lex hold for distinct $a,b$, neither can arise
from a strict comparison of $R$; both must arise from $S$, contradicting
its antisymmetry when $S$ is linear.
\end{proof}

Fix the numerical priority $a\preceq b\leftrightarrow a\le b$.
For $z<m$, define the winner-first priority
\[
 a\preceq_z b\ \leftrightarrow\
 a=b\ \lor\ a=z\ \lor\ (b\ne z\land a<b).
\]
Both are linear orders. For the second, a comparison involving $z$
puts $z$ first; on the complement of $\{z\}$ comparisons are numerical.
For a three-element chain, if its first element is $z$, the desired
comparison holds; if its middle or last element is $z$, both premises
force the preceding element to be $z$. In the remaining case numerical
transitivity applies. This checks its transitivity as well as the pair
cases for totality and antisymmetry.

\begin{lemma}[Refinement and elevation]\label{lem:operations}
Let $R$ be a weak order on $[m]$ and let $z<m$.
Set $\Rfn(R)=\Lex(R,\preceq)$ and
$\Rfn_z(R)=\Lex(R,\preceq_z)$. These are linear orders, preserve every
strict comparison of $R$, and equal $R$ if $R$ is linear.
If $z\sim_R y$ and $y\ne z$, then $z\succ_{\Rfn_z(R)}y$.
For $S\subseteq[m]$, let
\[
 \Top_S(R)(a,b)\ \leftrightarrow\
 (a\in S\land b\notin S)\ \lor\
 ((a\in S\leftrightarrow b\in S)\land R(a,b)).
\]
Then $\Top_S(R)$ is a weak order, and it is linear if $R$ is linear.
It preserves both comparisons within $S$ and within its complement.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:lex} applies to the weak order $R$ and the linear
priorities $\preceq$ and $\preceq_z$.
A strict comparison of $R$ is selected by the first disjunct and its
reverse is excluded by both disjuncts. On a linear order a distinct pair
already has a strict direction, so refinement changes nothing; the
diagonal is also unchanged. On a tied pair involving $z$, the priority
selects $z$ strictly first.
For elevation, the relation $M_S(a,b)\leftrightarrow(a\in S\lor b\notin S)$
is a weak order: it has an upper class $S$ and a lower complementary
class, and a direct check of the two membership bits gives transitivity.
Equivalently, if $aM_Sb$ and $bM_Sc$ but not $aM_Sc$, then $a\notin S$
and $c\in S$; the first premise forces $b\notin S$ while the second
forces $b\in S$, a contradiction.
The formula for $\Top_S(R)$ equals $\Lex(M_S,R)$, proving its validity
by Lemma~\ref{lem:lex}. The displayed formula proves preservation inside
each class. If $R$ is linear, pairs inside a class are antisymmetric
and pairs across classes are strict, proving linearity.
\end{proof}

\section{Elementary binary coding}\label{app:coding}
The proofs here use the theory specified in Section~\ref{sec:theory}.
Every formula used for induction is bounded in the language containing
$E$. Exponential arithmetic and division are stated separately so that
all later graph bounds have established arithmetic meanings.
Prescribed entries in a comprehension construction always have a fixed
bounded graph; no arbitrary second-order function is a parameter of
the induction schema.

\begin{lemma}[Exponential arithmetic]\label{lem:exp}
The theory proves $E(x)>0$, $E(x)\ge x+1$,
$E(x+y)=E(x)E(y)$, and monotonicity of $E$.
\end{lemma}
\begin{proof}
Positivity follows by induction from $E(0)=1$ and doubling. Induction in
$x$ proves $E(x)\ge x+1$: the successor step uses
$2(x+1)\ge x+2$. For the product identity use induction in $y$ with $x$
as parameter. At zero the two sides equal $E(x)$; at the successor both
sides double. If $x\le y$, choose $z\le y$ with $y=x+z$. The product
identity and positivity give $E(y)=E(x)E(z)\ge E(x)$. All induction
formulas just displayed are quantifier-free. The bounded witnesses for
the difference $z$ need no new function symbol.
\end{proof}

\Needspace{9\baselineskip}
\begin{lemma}[Division]\label{lem:division}
For $d>0$ and $s\ge0$ there are unique $q\le s$ and $r<d$ with
$s=qd+r$.
\end{lemma}
\begin{proof}
Induct in $s$ on $\exists q\le s\exists r<d\,(s=qd+r)$.
At zero use $q=r=0$. Given $q,r$, if $r+1<d$ use $q,r+1$; otherwise
$r+1=d$ and use $q+1,0$. The new quotient is at most $s+1$.
For uniqueness, if $q<q'$, then
$qd+r<qd+d\le q'd\le q'd+r'$, contradicting equality of the two
expressions for $s$. The case $q'<q$ is identical
with the labels exchanged. Thus $q=q'$ and cancellation gives $r=r'$.
The induction matrix is bounded in the language without $E$.
\end{proof}

\begin{lemma}[Rectangular addresses]\label{lem:addresses}
For positive $a_0,b_0$ and any $c_0$, the map
$(i,j,k)\mapsto i(a_0b_0)+jb_0+k$ gives precisely the addresses
below $c_0a_0b_0$ once each, where $i<c_0$, $j<a_0$, $k<b_0$.
The two-coordinate formula $ib_0+k$ gives the analogous addresses
below $c_0b_0$.
\end{lemma}
\begin{proof}
If $i<c_0$, $j<a_0$ and $k<b_0$, then
$jb_0+k<(j+1)b_0\le a_0b_0$ and the total is below $(i+1)a_0b_0$.
Conversely, divide the address by $a_0b_0$ and divide the remainder
by $b_0$. Comparison of quotients gives $i<c_0$ and $j<a_0$.
Uniqueness follows from the two unique divisions. The two-coordinate
case is the single division by $b_0$.
\end{proof}

\begin{lemma}[Bounded binary comprehension]\label{lem:comprehension}
For each fixed $\Delta_0(E)$ formula $\varphi(j,\vec a)$ the theory proves
\[
 \forall u\ \exists!s<E(u)\ \forall j<u\,
       (\Bit(s,j)\leftrightarrow\varphi(j,\vec a)).
\]
No set-comprehension axiom is being used.
\end{lemma}
\begin{proof}
Fix $u,\vec a$ and induct in $t$ on
\[
 t\le u\ \to\
 \exists s<E(t)\forall j<t
   (\Bit(s,j)\leftrightarrow\varphi(j,\vec a)).
\]
At zero use $s=0$. At $t<u$, keep $s$ if $\neg\varphi(t,\vec a)$ and
use $s+E(t)$ otherwise. In both cases the result is less than $E(t+1)$.
For $j<t$, write $t=j+1+z$ with $z\le t$.
Lemma~\ref{lem:exp} gives $E(t)=E(j+1)E(z)$, so the remainder modulo
$E(j+1)$ does not change. At position $t$, $s<E(t)$ gives a zero bit,
and $s+E(t)$ gives a one bit. The induction matrix is $\Delta_0(E)$.

For uniqueness, induct in $u$ on the bounded formula
\[
 \forall s,s'<E(u)\,
 [(\forall j<u\ [\Bit(s,j)\leftrightarrow\Bit(s',j)])\to s=s'].
\]
At the successor split each number by
division by $E(u)$; because both are below $2E(u)$ the quotients are
zero or one. Equality of the top bit makes them equal. Removing that
common multiple of $E(u)$ preserves all lower bits by the divisibility
argument above. The induction hypothesis makes the remainders equal,
and hence the original numbers equal. The zero case only contains zero.
\end{proof}

The width-$h$ block entry $a$ of $u$ at position $i$
has the bounded graph
\begin{equation}\label{eq:block}
 a<E(h)\ \land\
 \exists q\le u\exists r<E(hi)\exists t\le u\,
 [u=qE(hi)+r\land q=tE(h)+a].
\end{equation}
This is $\operatorname{Bl}(u,h,i,a)$. The graph expresses two
successive divisions by positive powers of
$2$, so Lemma~\ref{lem:division} proves its totality and uniqueness,
including for $u=0$. Lemma~\ref{lem:selection} uses this convention
to read blocks. All occurrences of row and list entries
in the body can be expanded by this formula. A chosen winner is
instead read from a unique one-bit in its width-$m$ block, as specified
in Section~\ref{sec:rules}.

\begin{lemma}[Blocks and bounded selection]\label{lem:selection}
A list of $t$ numbers below $E(h)$, $h>0$, is coded by $ht$ bits.
Its $i$th entry is the remainder of the quotient by $E(hi)$ on division
by $E(h)$, and is uniquely determined. If a fixed bounded relation
$\psi(i,a)$ satisfies $\forall i<t\exists a<K\,\psi(i,a)$, with $K>0$,
the least witnesses can be coded in blocks of width $K$, in a number
less than $E(Kt)$.
\end{lemma}
\begin{proof}
Division twice gives the block value and its bound $E(h)$.
For the bit at position $j<h$ of a block $a$, write
$u=qE(hi)+r$, $q=tE(h)+a$ and $a=bE(j+1)+c$, with
$r<E(hi)$ and $c<E(j+1)$. The remainder of $u$ modulo
$E(hi+j+1)$ is $cE(hi)+r$, by the product law and $j+1\le h$.
This is at least $E(hi+j)$ exactly when $c\ge E(j)$, since
$r<E(hi)$. Division therefore identifies the bit with that of $u$
at position $hi+j$.
Conversely, comprehension on $ht$ positions constructs any specified
blocks. Its uniqueness identifies the list by its entries.

For least witnesses, fix $i$ and induct in $b$ on
\[
 b\le K\ \to\
 \bigl[(\exists a<b\,\psi(i,a))\ \to\
 \exists a<b\,[\psi(i,a)\land\forall z<a\neg\psi(i,z)]\bigr].
\]
At zero the existential antecedent is false. For $b<K$, at $b+1$
retain the least witness below $b$ if it exists. Otherwise $b$ is the
only possible witness below $b+1$. The instance at $b=K$ gives existence
of the least witness whenever there is a witness below $K$.
Uniqueness follows by comparing two purported least witnesses.
Let $\chi(i,a)$ be $\psi(i,a)\land\forall z<a\neg\psi(i,z)$.
For $i<t,j<K$ prescribe the bit $iK+j$ by
$\exists a<K[\chi(i,a)\land\Bit(a,j)]$.
Comprehension supplies the code. Since $a<K\le E(K)$, each entry fits.
Every existential witness had the bound $K$ before the list was formed;
there is no application of unbounded collection or functional choice.
\end{proof}

\begin{lemma}[Scanning a bounded predicate]\label{lem:scan}
Let $h,H>0$, $H\le E(h)$, and let $\chi(z)$ be a fixed bounded formula.
There is a unique pair $(t,u)$ with $t\le H$ and $u<E(hH)$ such that
the first $t$ width-$h$ blocks of $u$ list in strictly increasing order
exactly those $z<H$ satisfying $\chi(z)$, and all remaining blocks at
positions below $H$ are zero.
\end{lemma}
\begin{proof}
Induct on $s\le H$ on the existence of $t\le s$ and $u<E(hH)$ with
\[
 \begin{aligned}
 &\forall i<t\,\exists a<s\,[\operatorname{Bl}(u,h,i,a)\land\chi(a)],\\
 &\forall a<s\,[\chi(a)\to\exists i<t\,\operatorname{Bl}(u,h,i,a)],\\
 &\forall i,i'<t\,\forall a,b<E(h)\,
    [(i<i'\land\operatorname{Bl}(u,h,i,a)
       \land\operatorname{Bl}(u,h,i',b))\to a<b],\\
 &\forall i<H\,[t\le i\to\operatorname{Bl}(u,h,i,0)].
 \end{aligned}
\]
The induction matrix is the bounded existence of $t\le s$ and
$u<E(hH)$ satisfying these clauses, guarded by $s\le H$.
At zero use the empty list. If $\chi(s)$ is false, keep the list.
If it is true, append $s$ in position $t$, using $u+sE(ht)$.
To justify $u<E(ht)$, divide $u$ by $E(ht)$ and let
$r<E(ht)$ be the remainder. For $j<ht$, the difference $u-r$ is
a multiple of $E(ht)$ and hence of $E(j+1)$, so the lower bits agree.
For $ht\le j<hH$, division by $h$ gives $j=hi+\ell$ with
$t\le i<H$ and $\ell<h$. The unused-block condition and the
block-bit identity of Lemma~\ref{lem:selection} make the bit of $u$
zero; the bit of $r$ is zero since $r<E(ht)\le E(j)$.
Both numbers are below $E(hH)$, so uniqueness in
Lemma~\ref{lem:comprehension} gives $u=r<E(ht)$.
Consequently
\[
 u+sE(ht)<E(h)E(ht)=E(h(t+1))\le E(hH).
\]
Here $t\le s<H$ before appending. Previous blocks are unchanged,
the new entry exceeds every previous entry, and unused blocks stay zero.
This proves the successor step and gives existence at $s=H$.

For uniqueness take two such pairs $(t,u)$ and $(t',u')$. At each
$i<H$, read the block value if $i<t$ and the sentinel $E(h)$ otherwise.
The graph for this value is
\[
 V_{t,u}(i,a)\equiv a<E(h)+1\ \land\
 \bigl[(i<t\land\operatorname{Bl}(u,h,i,a))\lor(t\le i\land a=E(h))\bigr].
\]
Define the bounded disagreement predicate
\[
 \operatorname{Dis}(i)\equiv\exists a,b<E(h)+1\,
 [V_{t,u}(i,a)\land V_{t',u'}(i,b)\land a\ne b].
\]
If a disagreement exists below $H$, Lemma~\ref{lem:selection} gives
$i<H$ with $\operatorname{Dis}(i)\land\forall j<i\,\neg\operatorname{Dis}(j)$.
All active values are below $E(h)$.
Suppose the first list has the smaller value there. It is active.
By exactness of the image it must occur in the second list. At every
position before $i$ the two lists agree and the first list's values
are smaller than its value at $i$. From $i$ onwards, the second list
has either reached its sentinel or has active values at least as
large as its own value at $i$. Neither part can contain the smaller
value. Interchanging the lists excludes the other inequality.

The extended values therefore agree everywhere below $H$. Since the
sentinel is outside the range of active values, any difference in
length would give a disagreement at the shorter length. Thus $t=t'$.
The active blocks coincide and the remaining blocks are all zero.
The block-bit identity of Lemma~\ref{lem:selection} and bit
extensionality in Lemma~\ref{lem:comprehension} give $u=u'$.
\end{proof}

The arithmetic and coding arguments use quantifier-free induction for
the ordered semiring and exponential identities, and bounded induction
for division, binary comprehension and bit extensionality, bounded
minimization, and scan existence. Each application of comprehension
uses a fixed bit formula, and each minimization has a supplied search
bound. In the strategic and indexed reductions, the additional
inductions are \eqref{eq:indmono}--\eqref{eq:indref} and the
support-prefix induction in Lemma~\ref{lem:fullalgebra}. Their matrices
are bounded after expansion of the entry graphs.

Section~\ref{sec:language} uses a separate $\Delta_0(E)$ induction on
$\operatorname{Pow}(2,x,E(x))$ for the graph of exponentiation.
The structural reasoning that verifies the translation of each fixed
sentence takes place in the metatheory, outside the induction schema
of $\EA$.

\section{Relabelling, bounds, and limitations}\label{sec:bounds}
\subsection{Finite labels}\label{sec:labels}
For finite labelled sets $V\subseteq[v]$, $X\subseteq[x]$ given by
bit masks, $|V|>0,|X|\ge3$, scan their membership predicates by
Lemma~\ref{lem:scan}. Blocks of widths $v$ and $x$ give increasing
lists $\gamma_0,\ldots,\gamma_{n-1}$ and
$\delta_0,\ldots,\delta_{m-1}$, with codes below $E(v^2)$ and $E(x^2)$.
Their entries are distinct and their images are exactly $V$ and $X$.
The relabelled comparison is
$R'_i(a,b)=R_{\gamma_i}(\delta_a,\delta_b)$, not a literal restriction
to labels $[m]$.
Comprehension on $nm^2\le vx^2$ positions constructs it; the unique
position of a labelled winner is found below $m$.

This substitution preserves true comparisons, agreement outside a
coalition, and all quantifiers defining Pareto, SP, CSP and dictatorship,
because both lists are bijections onto their indicated finite sets.
For coalitions take preimages under $\gamma$: they commute with union,
relative complement and singletons, preserving Alg and At.
Permutations of weak orders are transported by the relation bijection
induced by $\delta$. Unique membership in~\eqref{eq:qp} is unchanged,
and its default row is transported just as every other row. Therefore
QPE is preserved too; alternatively transport coverage and use
Lemma~\ref{lem:coverage}. Indices remain below the same $K,J$.
Bits outside the labelled domains can be normalized to zero for an
inverse code; equality of arbitrary raw codes with irrelevant bits is
not asserted.

\Needspace{16\baselineskip}
\subsection{Coding bounds}\label{sec:codingbounds}
The nontrivial coding bounds used above are collected below:
\begin{center}\small
\begin{tabular}{ll}
\toprule
Object & Strict upper bound\\\midrule
Row, profile, menu & $D=E(m^2),\ B=E(nm^2),\ E(m)$\\
Choice and welfare tables & $E(mB),\ E(m^2B)$\\
Indexed coalition, profile, choice data & $E(nK),\ E(nm^2J),\ E(mJ)$\\
Permutation of weak rows & $U_b=E(m^2D)$\\
Coalition-index list & $S_b=E(KD)$\\
Uniform measurability map & $E(KJm^2)$\\
Optional representatives & $E(JB)$\\
Finite embedding map & $E(JZ),\quad Z=DU_bS_b$\\
Relabelling lists & $E(v^2),\ E(x^2)$\\\bottomrule
\end{tabular}
\end{center}
Each bound is a term with fixed exponent nesting. No tower whose
height varies with a voter, alternative or index count is formed.
For the uniform maps the hypotheses in Lemma~\ref{lem:maps} are
part of the corresponding existence assertions; the table lists their
coding bounds, not unconditioned existence claims.

\subsection{Limits of the auxiliary constructions}\label{sec:limits}
These examples delimit the constructions used above. The final
proposition is an obstruction to a proposed uniform bound on arbitrary
countable presentations; it does not quantify over such sequences
inside elementary arithmetic.

\begin{example}[Duplicate profiles need not have equal choices]\label{ex:duplicate}
For one voter, include all weak orders on three alternatives and a
second copy of $a\sim b\succ c$. Choose a maximum at every index,
but choose $a$ at one copy and $b$ at the other. Every outcome is
a true weak maximum, so all ordered pairs of indices obey SP. Pareto
holds, and so does strict-all-members CSP for the only nonempty
coalition. Use the full coalition algebra; every QP has a representative
among the listed profiles. Nevertheless equal profiles have different
chosen alternatives. This refutes exact extensionality, not
Lemma~\ref{lem:duplicates} or the transfer of dictatorship.
\end{example}

\begin{example}[Surjectivity and sections]\label{ex:sectiononto}
Repeat each of the one-voter weak profiles three times, choosing
alternative $0,1,2$ in its respective copy. The indexed rule is onto,
but the first representative of every profile chooses zero. Its section
is constant. No SP or Pareto is asserted of this example.
In the setting of Theorem~\ref{thm:indexed}, Pareto and coverage force
onto: the profile putting any fixed alternative strictly first exists,
and Pareto excludes all its competitors. Thus that theorem is not
using the false general claim about onto sections.
\end{example}

\begin{example}[Surjectivity does not ensure transitivity]\label{ex:bordacycle}
On two linear voters use Borda scores $2,1,0$ and tie priority $c,a,b$.
Unanimous top profiles show onto. At
$P=(a\succ b\succ c,\ b\succ c\succ a)$, elevation of $\{a,b\}$
gives totals $3,3$ on that pair, so its winner is $a$.
Elevation of $\{b,c\}$ gives unanimous $b\succ c$, so its winner is $b$.
Elevation of $\{a,c\}$ gives totals $3,3$ and winner $c$.
The induced relation cycles $a\succ b\succ c\succ a$.
Thus the strategic hypotheses of Lemma~\ref{lem:induced} cannot be
replaced by onto alone.
\end{example}

\begin{proposition}[Arbitrarily late representatives]\label{prop:delay}
There is no bound depending only on $n,m$ for the first representative
indices of all profiles in all arbitrary rich countable indexed
presentations, even with SP, Pareto and CSP.
\end{proposition}
\begin{proof}
Fix $n=1,m=3$, two different weak orders $R_0,R_1$, and any $M$.
Start a sequence with $M$ copies of $R_0$ and then append a periodic
enumeration of all weak orders. Use the full two-coalition algebra.
Every weak profile occurs in the tail, so every QP is represented.
Measurability is supplied by choosing the empty or full coalition for
each comparison. An embedding map can choose the occurrence in the
tail of the QP row. Always choose a maximum by a fixed numerical
priority. This is Pareto and SP because no improvement above a true
maximum is possible; CSP is the same for the single nonempty coalition.
The first occurrence of $R_1$ has index at least $M$.
For any proposed $H(n,m)$ choose $M>H(1,3)$. The presentation
contradicts its asserted bound. This is a counterexample to the proposed
uniform index bound, not to Gibbard--Satterthwaite.
\end{proof}

\section*{Use of generative AI}
Generative AI (ChatGPT) was used to assist with the mathematical development,
drafting, bibliographic research, and internal review of this manuscript.

\end{document}